\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{
 hidelinks,
 pdftitle={A negative answer to a problem of Reich on the Halpern iteration},
 pdfauthor={Bogdan Dumitru},
 pdfsubject={Divergence of the Halpern iteration in Banach spaces that are not smooth}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\linf}{\ell_\infty^2}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\clip}{clip}

\title{A negative answer to a problem of Reich on the Halpern iteration}
\author{Bogdan Dumitru\thanks{Faculty of Mathematics and
Computer Science, University of Bucharest, Romania.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Reich asked whether every Banach space $X$ admits a sequence
$(\lambda_n)$ in $(0,1)$ such that the Halpern iteration
$x_{n+1}=\lambda_nu+(1-\lambda_n)Tx_n$ converges to a fixed point of $T$
for every nonexpansive self-map $T$ of a weakly compact convex set
$C\subseteq X$ with the fixed point property. We show that no such
sequence exists when the norm of $X$ fails to be G\^ateaux
differentiable at some nonzero point. The counterexamples are self-maps
of compact convex sets of dimension at most two. The plane with the
maximum norm is therefore a space for which the answer is negative. For
compact convex sets we obtain a characterization in every normed space: a
sequence with the required property exists if and only if the norm is
smooth, and in that case $\lambda_n=1/(n+2)$ has this property. We also give one explicit
nonexpansive map of the plane with the maximum norm for which the
iteration diverges for $\lambda_n=(n+2)^{-a}$ with $0<a\le1$, and for
which the implicit path $z_t=tu+(1-t)Tz_t$ has no limit as $t\to0$. The
results have been verified in Lean.
\end{abstract}

\section{Introduction and results}

Let $X$ be a real normed space, let $C\subseteq X$ be nonempty and
convex, and let $T\colon C\to C$ be nonexpansive, that is,
$\norm{Tz-Tw}\le\norm{z-w}$ for $z,w\in C$. Given an \emph{anchor}
$u\in C$, a starting point $x_0\in C$ and parameters
$\lambda_n\in(0,1)$, the Halpern iteration~\cite{Halpern67} is
\begin{equation}\label{eq:halpern}
 x_{n+1}=\lambda_nu+(1-\lambda_n)Tx_n\qquad(n\ge0).
\end{equation}
A set $C$ has the \emph{fixed point property} if every nonexpansive
$T\colon C\to C$ has a fixed point. Reich posed the following
problem~\cite[Problem~6]{Reich83}, which we quote in the formulation
of~\cite{KL12}.

\begin{quote}
Let $X$ be a Banach space. Is there a sequence $(\lambda_n)$ such that
whenever a weakly compact convex subset $C$ of $X$ possesses the fixed
point property for nonexpansive mappings, then $(x_n)$ converges to a
fixed point of $T$ for all $x\in C$ and all nonexpansive mappings
$T\colon C\to C$?
\end{quote}

\noindent
Here $x=x_0$ is the starting point. The anchor is either $x$ itself or
an arbitrary point of $C$, depending on the source. Our counterexamples
satisfy $x_0=u$ and therefore cover both readings.

Two conditions on the parameters are necessary for convergence:
\begin{equation}\label{eq:C12}
 \lim_{n\to\infty}\lambda_n=0,\qquad
 \sum_{n=0}^\infty\lambda_n=\infty.
\end{equation}
Halpern~\cite{Halpern67} proved their necessity in Hilbert spaces.
They are not sufficient, even for the map $Tx=-x$ of the interval
$[-1,1]$, by an example of Suzuki~\cite[Example~5]{Suzuki09}. Positive
results combine
\eqref{eq:C12} with a regularity condition on $(\lambda_n)$ and with
smoothness of the norm. Wittmann~\cite{Wittmann92} proved convergence in
Hilbert spaces when $\sum\abs{\lambda_{n+1}-\lambda_n}<\infty$.
Reich~\cite{Reich80} treated uniformly smooth spaces and
$\lambda_n=(n+2)^{-a}$ with $0<a<1$, and Xu~\cite{Xu02} treated uniformly
smooth spaces under \eqref{eq:C12} and
$\lambda_n/\lambda_{n+1}\to1$. Shioji and Takahashi~\cite{ST97} and
Suzuki~\cite{Suzuki07} considered uniformly G\^ateaux differentiable
norms. Kohlenbach and Leu\c{s}tean~\cite{KL12} described the problem in
2012 as open in its full generality, and we are not aware of a later
solution.

We show that some smoothness is necessary. A normed space is
\emph{smooth} if its norm is G\^ateaux differentiable at every nonzero
point.

\begin{theorem}\label{thm:main}
Let $X$ be a real normed space that is not smooth, and let
$(\lambda_n)$ be a sequence in $(0,1)$. There are a nonempty compact
convex set $C\subseteq X$ contained in a subspace of dimension at most
two, a nonexpansive map $T\colon C\to C$ and a point $u\in C$ such that
the iteration~\eqref{eq:halpern} with $x_0=u$ does not converge to a
fixed point of $T$.

If $(\lambda_n)$ satisfies~\eqref{eq:C12}, then $C$, $T$ and $u$ can be
chosen so that, for every $x_0\in C$, the sequence $(x_n)$ has no limit,
although $\norm{x_n-Tx_n}\to0$.
\end{theorem}

A compact convex set is weakly compact and has the fixed point property
by Brouwer's theorem, because the sets in Theorem~\ref{thm:main} are
finite-dimensional. This gives the answer to Reich's problem.

\begin{corollary}\label{cor:reich}
If a Banach space $X$ is not smooth, then no sequence in $(0,1)$ has the
property required in Reich's problem. This applies to the plane
$\linf$ with the maximum norm, to $c_0$, $\ell_1$, $\ell_\infty$ and
$L_1[0,1]$, and to $C(K)$ for every compact Hausdorff space $K$ with at
least two points.
\end{corollary}

For compact convex sets, smoothness is also sufficient, and the two cases
are complementary.

\begin{corollary}\label{cor:finite}
Let $X$ be a real normed space of finite or infinite dimension. The
following are equivalent.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item[\textup{(i)}] $X$ is smooth.
\item[\textup{(ii)}] For $\lambda_n=1/(n+2)$, the iteration~\eqref{eq:halpern}
converges to a fixed point of $T$ for every nonempty compact convex
$C\subseteq X$, every nonexpansive $T\colon C\to C$ and all $u,x_0\in C$.
\item[\textup{(iii)}] Some sequence $(\lambda_n)$ in $(0,1)$ has the property stated
in~\textup{(ii)}.
\item[\textup{(iv)}] For every nonempty compact convex $C\subseteq X$, every
nonexpansive $T\colon C\to C$ and every $u\in C$, the solutions $z_t$ of
$z_t=tu+(1-t)Tz_t$ converge as $t\to0^+$.
\end{enumerate}
\end{corollary}

In finite dimensions every weakly compact set is compact, so
Corollary~\ref{cor:finite} describes completely when the answer to Reich's
question is positive. A smooth norm on a finite-dimensional space is
uniformly smooth, and in this case the implication from (i) to (iv) is due
to Reich~\cite{Reich80} and the implication from (i) to (ii) is due to
Xu~\cite{Xu02}. For compact convex sets in smooth spaces,
Zavidovique~\cite{Zavidovique19} proved the convergence in (iv). We include
a proof of both implications, which follows the known scheme. The converse
implications are new to our knowledge.

The map $T$ in Theorem~\ref{thm:main} depends on $(\lambda_n)$. For the
usual parameters a single map suffices, and in $\linf$ it has a closed
form. Explicit planar maps without convergence of the implicit path in~(iv)
were known before; see the end of this section. The following map has a
short formula, and the cluster points of the iteration can be determined.

\begin{proposition}\label{prop:explicit}
On $C=[-1,1]^2$ with the maximum norm, let $u=(1,-1)$ and
\begin{equation}\label{eq:explicit}
 T(x,y)=(\varphi,\varphi),\qquad
 \varphi=\frac{x+y}2-\frac{x-y}4\sin\Bigl(\log\frac{\abs{x-y}}2\Bigr),
\end{equation}
where the second term is $0$ if $x=y$. Then $T$ is a nonexpansive
self-map of $C$ whose fixed points are the points $(c,c)$ with
$\abs c\le1$, and the following hold.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item[\textup{(a)}] For $0<t<1$ the solution of $z_t=tu+(1-t)Tz_t$ satisfies
$Tz_t=-\tfrac12\sin(\log t)\,(1,1)$. Consequently $z_t$ has no limit as
$t\to0^+$.
\item[\textup{(b)}] Let $\lambda_n=(n+2)^{-a}$ with $0<a\le1$. For every $x_0\in C$,
the set of cluster points of $(x_n)$ is $\{(c,c):\abs c\le\sigma\}$,
where $\sigma=\tfrac12$ if $a<1$ and $\sigma=\tfrac1{2\sqrt2}$ if $a=1$.
\end{enumerate}
\end{proposition}

\paragraph{Method.}
If the norm is not differentiable at a unit vector $e$, there are two
distinct norm-one functionals $p$ and $q$ with $p(e)=q(e)=1$. We use maps
of the form $Tz=\varphi(z)e$, where $\varphi$ moves between $p$ and $q$ at
a rate that depends on the size of $p(z)-q(z)$. Along the iteration this
size is proportional to $\lambda_n$, and~\eqref{eq:halpern} reduces to a
scalar recursion in which $\varphi(x_n)$ is pulled towards a target that
depends on $\lambda_n$ only. Letting the target oscillate slowly as
$\lambda_n\to0$ produces divergence.

\paragraph{Related counterexamples.}
For special parameters, divergence in a space with a maximum norm can
be deduced from work on zero-sum games. Vigeral~\cite{Vigeral13}
constructed a stochastic game with four states and compact action sets
whose $n$-stage values $v_n$ and discounted values do not converge. The
stage payoff $g$ in his game depends only on the state, so the values
satisfy $v_n=\frac1ng+(1-\frac1n)Tv_{n-1}$ with a positively homogeneous
map $T$ that is nonexpansive on $\ell_\infty^4$. The sequence $(v_n)$ is
thus a Halpern iteration with $\lambda_n=1/(n+2)$ and $x_0=u=g$. Two of the
four states are absorbing and have constant values $1$ and $-1$, so the
iteration takes place in the plane with the maximum norm. By a
result in~\cite[Proposition~4.20]{Vigeral10}, the iteration for the same
$T$ and $u$ also diverges whenever $\lambda_n\to0$ and
$1/\lambda_{n+1}-1/\lambda_n\to0$.
Zavidovique~\cite[Appendix]{Zavidovique19} gave an explicit nonexpansive map
of a triangle in the plane with the $\ell_1$ norm for which the implicit
path does not converge. We have not found the connection of these examples
with Reich's problem in the literature. They concern one norm and
sufficiently regular parameters. A negative answer to Reich's problem
requires a counterexample for every sequence $(\lambda_n)$ in the same
space. Theorem~\ref{thm:main} provides such counterexamples in every space
that is not smooth. For the averages $T^nx/n$ of a nonexpansive map,
Kohlberg and Neyman~\cite{KN81} related convergence for all $T$ to
geometric properties of the norm.

\section{The construction}\label{sec:construction}

Throughout this section $X$ is a real normed space and $e\in X$ is a
unit vector at which the norm is not G\^ateaux differentiable. Every
space that is not smooth contains such a vector, by homogeneity of the
norm. There are then functionals $p,q\in X^*$ with
\begin{equation}\label{eq:pq}
 \norm p=\norm q=1,\qquad p(e)=q(e)=1,\qquad p\ne q.
\end{equation}
Indeed, for some $w\in X$ the right derivative of
$s\mapsto\norm{e+sw}$ at $s=0$ exceeds the left derivative, and the
Hahn--Banach theorem gives norm-one functionals that take the value $1$
at $e$ and the values of these two derivatives at $w$. Choose
$u\in X$ with $\norm u\le1$ and $p(u)\ne q(u)$. After interchanging $p$
and $q$ if necessary,
\begin{equation}\label{eq:rho}
 \rho:=p(u)-q(u)>0.
\end{equation}
Let $C$ be the closed unit ball of $\spn\{e,u\}$. The set $C$ is compact
and convex, and $e,u\in C$.

\begin{lemma}\label{lem:phi}
Let $h\colon\R\to\R$ be nondecreasing and $1$-Lipschitz with $h(0)=0$.
Define
\begin{equation}\label{eq:phi}
 \varphi(z)=p(z)-\rho\,h\Bigl(\frac{p(z)-q(z)}\rho\Bigr),\qquad
 Tz=\varphi(z)e\qquad(z\in C).
\end{equation}
Then $\abs{\varphi(z)-\varphi(w)}\le\norm{z-w}$ and
$\abs{\varphi(z)}\le\norm z$ for $z,w\in C$. The map $T$ is a
nonexpansive self-map of $C$, and its fixed points are the points $ce$
with $\abs c\le1$.
\end{lemma}

\begin{proof}
Let $\alpha=p(z-w)$ and $\beta=q(z-w)$, so that
$\abs\alpha,\abs\beta\le\norm{z-w}$. The arguments of $h$ at $z$ and $w$
differ by $(\alpha-\beta)/\rho$. Since $h$ is nondecreasing and
$1$-Lipschitz, the corresponding values of $\rho h$ differ by
$s(\alpha-\beta)$ for some $s\in[0,1]$. Hence
\[
 \varphi(z)-\varphi(w)=\alpha-s(\alpha-\beta)=(1-s)\alpha+s\beta,
\]
which proves the first estimate. The second estimate follows from the
first with $w=0$, because $\varphi(0)=0$. As $\norm e=1$, the map $T$ is
nonexpansive and sends $C$ into $C$. A fixed point has the form $ce$ with
$\abs c\le1$. Conversely, $\varphi(ce)=c-\rho h(0)=c$.
\end{proof}

The next lemma reduces the iteration to a scalar recursion. For $t>0$
put
\begin{equation}\label{eq:theta}
 \theta(t)=p(u)-\rho\,\frac{h(t)}t .
\end{equation}
Since $0\le h(t)/t\le1$, the number $\theta(t)$ lies between $q(u)$ and
$p(u)$, and therefore $\abs{\theta(t)}\le1$.

\begin{lemma}\label{lem:recursion}
Let $T$ be as in Lemma~\ref{lem:phi}, let $(x_n)$ be defined
by~\eqref{eq:halpern} with $x_0\in C$, and let $m_n=\varphi(x_n)$. Then,
for every $n\ge0$,
\begin{equation}\label{eq:recursion}
 m_{n+1}=(1-\lambda_n)m_n+\lambda_n\theta(\lambda_n),
\end{equation}
$\norm{x_{n+1}-m_ne}\le2\lambda_n$ and
$\norm{x_{n+1}-Tx_{n+1}}\le4\lambda_n$. If $(x_n)$ converges, then
$(m_n)$ converges.
\end{lemma}

\begin{proof}
By definition $x_{n+1}=\lambda_nu+(1-\lambda_n)m_ne$. Therefore
\[
 p(x_{n+1})=\lambda_np(u)+(1-\lambda_n)m_n,\qquad
 p(x_{n+1})-q(x_{n+1})=\rho\lambda_n,
\]
and \eqref{eq:phi} gives
$m_{n+1}=\lambda_np(u)+(1-\lambda_n)m_n-\rho h(\lambda_n)$, which
is~\eqref{eq:recursion}. Since $\abs{m_n}\le1$ and
$\abs{\theta(\lambda_n)}\le1$, we have
$\norm{x_{n+1}-m_ne}=\lambda_n\norm{u-m_ne}\le2\lambda_n$ and
$\abs{m_{n+1}-m_n}\le2\lambda_n$. The residual estimate follows from
$Tx_{n+1}=m_{n+1}e$. The last assertion holds because $\varphi$ is
continuous.
\end{proof}

The implicit path has a similar description. For $0<t<1$ the map
$z\mapsto tu+(1-t)Tz$ is a contraction of $C$, so it has a unique fixed
point $z_t$. The computation in the proof of
Lemma~\ref{lem:recursion}, with $\lambda_n=t$ and $x_n=x_{n+1}=z_t$,
gives $\varphi(z_t)=(1-t)\varphi(z_t)+t\theta(t)$, and hence
\begin{equation}\label{eq:path}
 \varphi(z_t)=\theta(t),\qquad Tz_t=\theta(t)e.
\end{equation}

\section{A single map for the usual parameters}

We apply Section~\ref{sec:construction} with the function
\begin{equation}\label{eq:hsin}
 h(t)=\frac t2+\frac t4\sin(\log\abs t)\quad(t\ne0),\qquad h(0)=0.
\end{equation}
For $t\ne0$ its derivative is
$\frac12+\frac14\bigl(\sin(\log\abs t)+\cos(\log\abs t)\bigr)$, which
lies in $[\frac12-\frac{\sqrt2}4,\frac12+\frac{\sqrt2}4]\subset(0,1)$.
Since $h$ is continuous, it is nondecreasing and $1$-Lipschitz. With
$c_0=\frac12(p(u)+q(u))$, formula~\eqref{eq:theta} becomes
\begin{equation}\label{eq:thetasin}
 \theta(t)=c_0-\frac\rho4\sin(\log t).
\end{equation}

\begin{proposition}\label{prop:general-explicit}
Let $X$ be a real normed space that is not smooth, and let $C$, $u$ and
$T$ be as in Section~\ref{sec:construction} with $h$
from~\eqref{eq:hsin}.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item[\textup{(a)}] The solutions $z_t$ of $z_t=tu+(1-t)Tz_t$ have no limit as
$t\to0^+$.
\item[\textup{(b)}] If $\lambda_n=(n+2)^{-a}$ with $0<a\le1$, then for every $x_0\in C$
the set of cluster points of $(x_n)$ is
$\{ce:\abs{c-c_0}\le\sigma\}$, where $\sigma=\rho/4$ if $a<1$ and
$\sigma=\rho/(4\sqrt2)$ if $a=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (a) follows from~\eqref{eq:path} and~\eqref{eq:thetasin}, because
$T$ is continuous and $\theta(t)$ has no limit as $t\to0^+$.

For part (b), Lemma~\ref{lem:recursion} shows that it suffices to find
the cluster points of $(m_n)$. We have
$\theta(\lambda_n)=c_0+\frac\rho4\sin(a\log(n+2))$.

Let $a=1$. Multiplying~\eqref{eq:recursion} by $n+2$ gives
\[
 (n+2)(m_{n+1}-c_0)=(n+1)(m_n-c_0)+\frac\rho4\sin(\log(n+2)),
\]
and summation yields
\[
 m_n-c_0=\frac1{n+1}\Bigl(m_0-c_0
 +\frac\rho4\sum_{k=2}^{n+1}\sin(\log k)\Bigr).
\]
An antiderivative of $\sin(\log s)$ is
$\frac s2(\sin(\log s)-\cos(\log s))
=\frac s{\sqrt2}\sin(\log s-\frac\pi4)$. The derivative of $\sin(\log s)$
is bounded by $1/s$, so the sum differs from the corresponding integral
by $O(\log n)$. Consequently
\[
 m_n=c_0+\frac\rho{4\sqrt2}\sin\Bigl(\log n-\frac\pi4\Bigr)+o(1).
\]
Since $\log n\to\infty$ and $\log(n+1)-\log n\to0$, the cluster points of
$(m_n)$ form the interval $[c_0-\sigma,c_0+\sigma]$ with
$\sigma=\rho/(4\sqrt2)$.

Let $0<a<1$ and put $d_n=m_n-\theta(\lambda_n)$. By~\eqref{eq:recursion},
\[
 d_{n+1}=(1-\lambda_n)d_n+\theta(\lambda_n)-\theta(\lambda_{n+1}),
 \qquad
 \abs{\theta(\lambda_n)-\theta(\lambda_{n+1})}
 \le\frac{\rho a}4\log\frac{n+3}{n+2}\le\frac\rho{4(n+2)} .
\]
The last bound equals $\lambda_n\varepsilon_n$ with
$\varepsilon_n=\frac\rho4(n+2)^{a-1}\to0$. Because
$\sum\lambda_n=\infty$, the inequality
$\abs{d_{n+1}}\le(1-\lambda_n)\abs{d_n}+\lambda_n\varepsilon_n$ implies
$d_n\to0$. The cluster points of $(m_n)$ are therefore those of
$c_0+\frac\rho4\sin(a\log(n+2))$, which form the stated interval.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:explicit}]
In $\linf$ take $e=(1,1)$, $u=(1,-1)$, $p(x,y)=x$ and $q(x,y)=y$. Then
$\rho=2$, $c_0=0$, the set $C$ is $[-1,1]^2$, and~\eqref{eq:phi} with $h$
from~\eqref{eq:hsin} is~\eqref{eq:explicit}. The assertions follow from
Lemma~\ref{lem:phi}, equations~\eqref{eq:path} and~\eqref{eq:thetasin},
and Proposition~\ref{prop:general-explicit}.
\end{proof}

\section{Proof of the main theorem}

For arbitrary parameters satisfying~\eqref{eq:C12} we need a function $h$
adapted to the sequence. By~\eqref{eq:recursion}, the values of $h$
matter only at the points $\lambda_n$. The next lemma allows us to
prescribe the ratio $h(t)/t$ on groups of points that are separated by a
factor of at least $3$.

\begin{lemma}\label{lem:profile}
Let $S\subset(0,\infty)$ and $\alpha\colon S\to[\frac14,\frac34]$ be such
that, for $s,t\in S$ with $s<t$, either $\alpha(s)=\alpha(t)$ or
$3s\le t$. There is a nondecreasing $1$-Lipschitz function
$h\colon\R\to\R$ with $h(0)=0$ and $h(s)=\alpha(s)s$ for $s\in S$.
\end{lemma}

\begin{proof}
Put $S_0=S\cup\{0\}$, $v(s)=\alpha(s)s$ for $s\in S$, and $v(0)=0$. We
claim that
\begin{equation}\label{eq:compat}
 0\le v(t)-v(s)\le t-s\qquad(s,t\in S_0,\ s<t).
\end{equation}
This is clear if $s=0$ or $\alpha(s)=\alpha(t)$. Otherwise $3s\le t$, and
\[
 v(t)-v(s)\ge\tfrac14t-\tfrac34s\ge0,\qquad
 (t-s)-(v(t)-v(s))=(1-\alpha(t))t-(1-\alpha(s))s
 \ge\tfrac14t-\tfrac34s\ge0.
\]
Define $h(t)=\inf_{s\in S_0}\bigl(v(s)+\max\{t-s,0\}\bigr)$. Each function
in the infimum is nonnegative, nondecreasing and $1$-Lipschitz in $t$, so
$h$ is finite, nondecreasing and $1$-Lipschitz. For $t\in S_0$ the choice
$s=t$ gives $h(t)\le v(t)$, and~\eqref{eq:compat} gives
$v(s)+\max\{t-s,0\}\ge v(t)$ for all $s\in S_0$. Hence $h=v$ on $S_0$.
\end{proof}

\begin{proposition}\label{prop:divergence}
Let $X$ be a real normed space that is not smooth, let $C$ and $u$ be as
in Section~\ref{sec:construction}, and let $(\lambda_n)$ be a sequence in
$(0,1)$ satisfying~\eqref{eq:C12}. There is a nonexpansive map
$T\colon C\to C$ such that, for every $x_0\in C$, the
sequence~\eqref{eq:halpern} has no limit and $\norm{x_n-Tx_n}\to0$.
\end{proposition}

\begin{proof}
We choose integers $0\le a_1<b_1\le a_2<b_2\le\cdots$ such that the
blocks $B_j=\{n:a_j\le n<b_j\}$ satisfy
\begin{equation}\label{eq:blocks}
 \sum_{n\in B_j}\lambda_n\ge j,\qquad
 3\lambda_n\le\lambda_k\quad\text{whenever }k\in B_i,\ n\in B_j,\ i<j.
\end{equation}
Given $b_{j-1}$, the second condition holds if $a_j\ge b_{j-1}$ is large,
because $\lambda_n\to0$ and the finitely many numbers $\lambda_k$ with
$k<b_{j-1}$ are positive. The first condition then holds if $b_j$ is
large, because $\sum\lambda_n=\infty$.

Let $\alpha_j=\frac14$ for odd $j$ and $\alpha_j=\frac34$ for even $j$.
Set $S=\{\lambda_n:n\in\bigcup_jB_j\}$ and $\alpha(\lambda_n)=\alpha_j$
for $n\in B_j$. By~\eqref{eq:blocks}, $\alpha$ is well defined and
satisfies the hypothesis of Lemma~\ref{lem:profile}. Let $h$ be the
function from that lemma and let $T$ be the map~\eqref{eq:phi}. For
$n\in B_j$ we have $h(\lambda_n)=\alpha_j\lambda_n$, and hence
\[
 \theta(\lambda_n)=c_j:=p(u)-\alpha_j\rho .
\]
By~\eqref{eq:recursion}, $m_{n+1}-c_j=(1-\lambda_n)(m_n-c_j)$ for
$n\in B_j$. Since $\abs{m_{a_j}}\le1$ and $\abs{c_j}\le1$, it follows that
\[
 \abs{m_{b_j}-c_j}\le2\prod_{n\in B_j}(1-\lambda_n)
 \le2\exp\Bigl(-\sum_{n\in B_j}\lambda_n\Bigr)\le2e^{-j}.
\]
Thus $m_{b_j}$ converges to $p(u)-\frac14\rho$ along odd $j$ and to
$p(u)-\frac34\rho$ along even $j$. These limits differ because $\rho>0$.
The sequence $(m_n)$ diverges, and so does $(x_n)$ by
Lemma~\ref{lem:recursion}. The same lemma gives
$\norm{x_{n+1}-Tx_{n+1}}\le4\lambda_n\to0$.
\end{proof}

It remains to treat parameters that violate~\eqref{eq:C12}. The
following statement holds in every nonzero space and needs no assumption
on the norm. Its second part requires some care because the iteration
starts at the anchor.

\begin{proposition}\label{prop:necessity}
Let $X\ne\{0\}$ be a real normed space, let $e\in X$ be a unit vector,
and let $C=\{se:\abs s\le1\}$. If a sequence $(\lambda_n)$ in $(0,1)$
violates~\eqref{eq:C12}, there is a nonexpansive map $T\colon C\to C$ with
a unique fixed point such that the iteration~\eqref{eq:halpern} with
$x_0=u=e$ does not converge to this fixed point.
\end{proposition}

\begin{proof}
If $\lambda_n\not\to0$, let $T=0$. Then $x_{n+1}=\lambda_ne$ does not
converge to the fixed point $0$.

Suppose that $\sum\lambda_n<\infty$. For $0<r\le1$ let
$\clip_r(s)=\max\{-r,\min\{r,s\}\}$ and $T_r(se)=-\clip_r(s)e$. The map
$T_r$ is a nonexpansive self-map of $C$ with unique fixed point $0$. Its
Halpern iteration is $x_n=s_ne$ with $s_0=1$ and
\[
 s_{n+1}=\lambda_n-(1-\lambda_n)\clip_r(s_n).
\]
Let $Q_n=\prod_{k<n}(1-\lambda_k)$. The numbers $Q_n$ decrease to a limit
$Q>0$. Put $\kappa=\min\{\lambda_0,1-\lambda_0\}$ and $\eta=\kappa Q$.
Denote the sequence for $r=1$ by $(s_n)$ and the sequence for $r=1-\eta$
by $(t_n)$. We show that $s_n$ and $t_n$ cannot both tend to $0$.

First, $1-\abs{s_n}\ge2\kappa Q_n$ for $n\ge1$. For $n=1$ we have
$s_1=2\lambda_0-1$ and $1-\abs{s_1}=2\kappa$. The induction step follows
from $\abs{s_{n+1}}\le\lambda_n+(1-\lambda_n)\abs{s_n}$, which gives
$1-\abs{s_{n+1}}\ge(1-\lambda_n)(1-\abs{s_n})$. In particular,
$\abs{s_n}\le1-2\eta$ for $n\ge1$.

Next, $\abs{t_n-s_n}=\eta Q_n$ for $n\ge1$. For $n=1$ we have
$t_1=\lambda_0-(1-\lambda_0)(1-\eta)$, so $t_1-s_1=(1-\lambda_0)\eta$. If
the claim holds for some $n\ge1$, then
$\abs{t_n}\le(1-2\eta)+\eta=1-\eta$. Neither truncation is active at step
$n$, and $t_{n+1}-s_{n+1}=-(1-\lambda_n)(t_n-s_n)$. This proves the claim
for $n+1$.

Since $\abs{t_n-s_n}\ge\eta Q>0$ for all $n\ge1$, at least one of the two
sequences does not tend to $0$. The corresponding map $T_r$ has the
required property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $(\lambda_n)$ satisfies~\eqref{eq:C12}, apply
Proposition~\ref{prop:divergence}. Otherwise apply
Proposition~\ref{prop:necessity}.
\end{proof}

\begin{remark}\label{rem:endpoints}
Theorem~\ref{thm:main} remains true if the parameters may take the values
$0$ and $1$. The case $\lambda_n\not\to0$ is unchanged. If
$\lambda_n\to0$, only finitely many $\lambda_n$ equal $1$. Suppose first
that $\sum\lambda_n=\infty$. Equation~\eqref{eq:recursion} reads
$m_{n+1}=m_n$ when $\lambda_n=0$, so it suffices to choose the blocks
after the last index with $\lambda_n=1$ and to omit the indices with
$\lambda_n=0$ from them. Suppose now that $\sum\lambda_n<\infty$. The
iteration returns to $u$ after the last index with $\lambda_n=1$, so we
may discard the initial part and assume that $\lambda_n<1$ for all $n$.
If $\lambda_n=0$ for all even $n$, then $T_1$ gives $s_n=(-1)^n$.
Otherwise let $N$ be the least even index with $\lambda_N>0$. For
$r=1$ we have $(-1)^ns_n=1$ for $n\le N$. For $r<1$ we have
$(-1)^nt_n\in[r,1]$ for $n\le N$, so $\clip_r(t_N)=r$. The proof of
Proposition~\ref{prop:necessity} then applies from index $N$ on, with
$\lambda_0$ replaced by $\lambda_N$ and with products starting at $k=N$.
\end{remark}

\section{Consequences and remarks}

\begin{proof}[Proof of Corollary~\ref{cor:reich}]
The first statement was derived after Theorem~\ref{thm:main}. The listed
spaces are not smooth. The norm of $\linf$ is not differentiable at
$(1,1)$, and the norms of $c_0$ and $\ell_\infty$ are not differentiable
at the sum of the first two unit vectors. The norm of $\ell_1$ is not
differentiable at the first unit vector, and that of $L_1[0,1]$ is not
differentiable at the indicator function of $[0,\frac12]$. In $C(K)$ the
evaluations at two distinct points are distinct support functionals at
the constant function $1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
Clearly (ii) implies (iii). By Theorem~\ref{thm:main}, (iii) implies (i),
and by Proposition~\ref{prop:general-explicit}(a), (iv) implies (i).
Suppose that $X$ is smooth. For $y\in X$ choose $J_y\in X^*$ with
$\norm{J_y}\le1$ and $J_y(y)=\norm y$. For $y\ne0$ this functional is
unique, and $J_{-y}=-J_y$. If $y_i\to y\ne0$, then $J_{y_i}(v)\to J_y(v)$
for every $v\in X$, because every weak$^*$ cluster point $f$ of $(J_{y_i})$
satisfies $\norm f\le1$ and $f(y)=\norm y$. Let $C$, $T$ and $u$ be as in
(ii), and let $D$ be the diameter of $C$.

\emph{(i) implies (iv).} Let $q\in C$ be a fixed point of $T$. From
$z_t=tu+(1-t)Tz_t$ we get $t(u-z_t)=(1-t)(z_t-Tz_t)$, and
\[
 J_{z_t-q}(z_t-Tz_t)=\norm{z_t-q}-J_{z_t-q}(Tz_t-Tq)
 \ge\norm{z_t-q}-\norm{Tz_t-Tq}\ge0.
\]
Hence $J_{z_t-q}(u-z_t)\ge0$. By compactness $z_t$ has cluster points as
$t\to0^+$, and they are fixed by $T$ because $z_t-Tz_t=t(u-Tz_t)$. If $z$
is a cluster point and $q\ne z$ is a fixed point, then
\begin{equation}\label{eq:sunny}
 J_{z-q}(u-z)\ge0 .
\end{equation}
Suppose that $z\ne z'$ are cluster points. By~\eqref{eq:sunny} we have
$J_{z-z'}(u-z)\ge0$ and $J_{z'-z}(u-z')\ge0$. The second inequality reads
$J_{z-z'}(u-z')\le0$, and subtraction gives
$0\le J_{z-z'}(z'-z)=-\norm{z-z'}$, a contradiction. Hence $z_t$ converges
to a fixed point $l$.

\emph{(i) implies (ii).} We use the following elementary
fact~\cite{Xu02}. If $a_n\ge0$, $\gamma_n\in[0,1]$, $\sum\gamma_n=\infty$,
$\limsup b_n\le0$ and $a_{n+1}\le(1-\gamma_n)a_n+\gamma_nb_n$, then
$a_n\to0$. The sequence $\lambda_n=1/(n+2)$ satisfies~\eqref{eq:C12} and
$\lambda_n/\lambda_{n+1}\to1$. For $n\ge1$,
\[
 \norm{x_{n+1}-x_n}\le(1-\lambda_n)\norm{x_n-x_{n-1}}
 +\lambda_n\Bigl\lvert1-\frac{\lambda_{n-1}}{\lambda_n}\Bigr\rvert D .
\]
Hence $x_{n+1}-x_n\to0$. Since $x_{n+1}-Tx_n=\lambda_n(u-Tx_n)\to0$, all
cluster points of $(x_n)$ are fixed by $T$. Let $l$ be the limit in (iv)
and put $c_n=\norm{x_{n+1}-l}\,J_{x_{n+1}-l}(u-l)$. We have
$x_{n+1}-l=\lambda_n(u-l)+(1-\lambda_n)(Tx_n-Tl)$. Applying
$\norm{x_{n+1}-l}\,J_{x_{n+1}-l}$ to this identity gives
\begin{align*}
 \norm{x_{n+1}-l}^2
 &\le\lambda_nc_n+(1-\lambda_n)\norm{x_n-l}\norm{x_{n+1}-l}\\
 &\le\lambda_nc_n+\tfrac12(1-\lambda_n)
 \bigl(\norm{x_n-l}^2+\norm{x_{n+1}-l}^2\bigr).
\end{align*}
With $\gamma_n=2\lambda_n/(1+\lambda_n)$ this reads
$\norm{x_{n+1}-l}^2\le(1-\gamma_n)\norm{x_n-l}^2+\gamma_nc_n$. It remains
to show that $\limsup c_n\le0$. Pass to a subsequence along which $c_n$
converges to $\limsup c_n$ and $x_{n+1}$ converges to some $w$. The point
$w$ is fixed by $T$. If $w=l$, then $c_n\to0$ along the subsequence.
Otherwise the limit is
$\norm{w-l}\,J_{w-l}(u-l)=-\norm{w-l}\,J_{l-w}(u-l)\le0$
by~\eqref{eq:sunny} with $z=l$ and $q=w$. Hence $x_n\to l$.
\end{proof}

\paragraph{Dependence on the norm.}
The property in Reich's problem depends on the norm and not only on the
isomorphism class of the space, and it can be destroyed by an arbitrarily
small change of the norm.

\begin{proposition}\label{prop:renorm}
Let $(X,\norm\cdot)$ be a real normed space of dimension at least two and
let $\varepsilon>0$. There is a norm $\abs{\,\cdot\,}$ on $X$ with
$\norm x\le\abs x\le(1+\varepsilon)\norm x$ for all $x\in X$ such that
$(X,\abs{\,\cdot\,})$ is not smooth.
\end{proposition}

\begin{proof}
Let $e$ be a unit vector and let $f\in X^*$ satisfy $\norm f=f(e)=1$. Put
$\abs x=\max\{\norm x,(1+\varepsilon)\abs{f(x)}\}$. This norm satisfies the
two inequalities. Choose $w\ne0$ with $f(w)=0$. The function
$x\mapsto\norm x-(1+\varepsilon)f(x)$ is negative at $e$ and positive at
$w$, so it vanishes at some point $x$ of the segment joining $e$ and $w$.
The vectors $e$ and $w$ are linearly independent, so $x\ne0$ and
$\abs x=\norm x=(1+\varepsilon)f(x)$. Let $g\in X^*$ satisfy $\norm g=1$ and
$g(x)=\norm x$. Both $g$ and $(1+\varepsilon)f$ have dual norm at most $1$
with respect to $\abs{\,\cdot\,}$ and take the value $\abs x$ at $x$. They
are distinct because $\norm{(1+\varepsilon)f}=1+\varepsilon\ne\norm g$. The
norm $\abs{\,\cdot\,}$ is therefore not G\^ateaux differentiable at $x$.
\end{proof}

In a Hilbert space the parameters $\lambda_n=1/(n+2)$ have the property
in Reich's problem by Wittmann's theorem~\cite{Wittmann92}. By
Proposition~\ref{prop:renorm} and Corollary~\ref{cor:reich}, a Hilbert
space of dimension at least two has equivalent norms, arbitrarily close to
the original one, for which no sequence has this property.

\paragraph{Order of the quantifiers.}
In Theorem~\ref{thm:main} the map depends on the parameters. This
dependence cannot be removed, because for a fixed map on a compact set
suitable parameters always exist.

\begin{proposition}\label{prop:quantifiers}
Let $C$ be a nonempty compact convex subset of a normed space, let
$T\colon C\to C$ be nonexpansive and let $u\in C$. There is a sequence
$(\lambda_n)$ in $(0,1)$ satisfying~\eqref{eq:C12} such that the
iteration~\eqref{eq:halpern} converges to a fixed point of $T$ for every
$x_0\in C$, with a limit that does not depend on $x_0$.
\end{proposition}

\begin{proof}
Let $z_t$ be the fixed point of the contraction $z\mapsto tu+(1-t)Tz$ of
$C$. By compactness there are $t_1>t_2>\cdots$ in $(0,1)$ with $t_k\to0$
such that $z_{t_k}$ converges to some $z\in C$. Since
$z_t-Tz_t=t(u-Tz_t)$, the point $z$ is fixed by $T$. Let $(\lambda_n)$
take the value $t_1$ for $M_1$ steps, then $t_2$ for $M_2$ steps, and so
on, where $M_kt_k\ge1$ and $(1-t_k)^{M_k}\operatorname{diam}C\le1/k$. This
sequence satisfies~\eqref{eq:C12}. During the steps with
$\lambda_n=t_k$,
\[
 \norm{x_{n+1}-z_{t_k}}=(1-t_k)\norm{Tx_n-Tz_{t_k}}
 \le(1-t_k)\norm{x_n-z_{t_k}}.
\]
The distance to $z_{t_k}$ does not increase during these steps and is at
most $1/k$ at the end of them. For $k\ge2$ it is therefore at most
$\frac1{k-1}+\norm{z_{t_{k-1}}-z_{t_k}}$ throughout the steps with
$\lambda_n=t_k$. This bound tends to $0$, so $x_n\to z$.
\end{proof}

\paragraph{Infinite-dimensional smooth spaces.}
By Corollary~\ref{cor:reich}, smoothness is necessary for a positive
answer in a given Banach space. Uniform smoothness is sufficient
by~\cite{Reich80,Xu02}. For the implicit path a weaker assumption is known
to be sufficient. Takahashi and Ueda~\cite{TU84} proved that the path
converges strongly if $X$ is reflexive, its norm is uniformly G\^ateaux
differentiable, and every weakly compact convex subset of $X$ has the fixed
point property. A recent preprint~\cite{OpenAI26} states that the last
assumption holds in every reflexive space. We do not know whether every
smooth Banach space, or every smooth reflexive space, admits a sequence as
in Reich's problem. The construction above does not
apply to such spaces, since it uses two support functionals at one point.

\section{Formal verification}

A Lean formalization accompanies this paper.\footnote{%
\url{https://github.com/bogdan27182/hr-papers}}
It covers
Theorem~\ref{thm:main}, Corollaries~\ref{cor:reich} and~\ref{cor:finite},
and Propositions~\ref{prop:explicit}, \ref{prop:general-explicit},
\ref{prop:renorm} and~\ref{prop:quantifiers}, including the spaces listed
in Corollary~\ref{cor:reich} and the parameters equal to $0$ or $1$ treated
in Remark~\ref{rem:endpoints}. The proofs use only the standard axioms of
Lean and the library Mathlib. The formalization does not include the results
quoted from the literature or the discussion of related work.

\section*{Acknowledgment}
The counterexamples, the proofs, the Lean formalization and the first
draft of this paper were produced with an AI assistant. The author is
responsible for reviewing the mathematical arguments and the results.

\end{document}